\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,
  urlcolor=MidnightBlue,bookmarksnumbered=true]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\coker}{coker}

\DeclareMathOperator{\Hilb}{Hilb}
\DeclareMathOperator{\Nm}{Nm}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathbb P}
\title{Natural cohomology of general Steiner bundles}
\author{Vlado Vojdanovski}
\date{}
\hypersetup{pdftitle={Natural cohomology of general Steiner bundles},
  pdfauthor={Vlado Vojdanovski}}
\begin{document}

\begin{abstract}
We prove that a general Steiner bundle on projective space over a
field of characteristic zero has natural cohomology.
The proof constructs a matrix of linear forms from multiplication
of sections on a curve. When the rank exceeds the dimension of the
projective space, a finite \'etale isogeny of elliptic curves splits
the bundles controlling the graded kernels and cokernels into
line bundles of equal degree. Choosing the auxiliary line bundle
outside a finite set gives maximal rank in every degree. A rational curve
provides the boundary case. Two open rank conditions then yield
the assertion for general matrices and all twists.
\end{abstract}
\maketitle

\section{Introduction}

Let $k$ be a field of characteristic zero. A vector bundle $F$ on
$\PP^n_k$ is a \emph{Steiner bundle} if it admits a presentation
\begin{equation}\label{eq:steiner}
 0\longrightarrow \OO_{\PP^n}(-1)^{\oplus t}
 \longrightarrow \OO_{\PP^n}^{\oplus(t+r)}
 \longrightarrow F\longrightarrow0.
\end{equation}
It has \emph{natural cohomology} if, for each integer $a$,
at most one of the groups $H^i(\PP^n,F(a))$ is nonzero.
Here $t\geq1$ and $r\geq n\geq1$; the parameter $r$ is the rank of $F$.

Coskun, Huizenga, and Smith conjecture that a general Steiner
bundle has natural cohomology~\cite[Conjecture~1.4]{chs}.
They recall the known case of $\PP^2$ and establish the conjecture
for rank divisible by $n$ and in an asymptotic range.
We prove the assertion for all the parameters above.

\begin{theorem}\label{thm:main}
Let $k$ have characteristic zero, and let $n\geq1$, $t\geq1$, and
$r\geq n$. In the affine space of $t\times(t+r)$ matrices of linear
forms in $S=k[x_0,\ldots,x_n]$, there is a nonempty Zariski open
subset on which every induced map
\begin{equation}\label{eq:mu}
 \mu_s:S_{s-1}^{\oplus(t+r)}\longrightarrow S_s^{\oplus t},
 \qquad s\geq0,
\end{equation}
has maximal rank, where $S_{-1}=0$.
For every matrix in this open subset, the transpose defines
a presentation~\eqref{eq:steiner}, and $F$ has natural cohomology.
\end{theorem}

The proof combines several established constructions. Arrondo
obtains Steiner bundles from multiplication of sections
in~\cite[Example~1.5]{arrondo} and gives elliptic examples
in~\cite[Remark~2.9]{arrondo}. The version using a generating
subspace of sections is explicit in Lazarsfeld and
Sheridan~\cite[Lemma~1.1]{lazarsfeld-sheridan}.
Elliptic evaluation kernels obtained by choosing one more
generating section than the rank of a globally generated bundle
and dualizing appear in Hein's appendix to
Brenner~\cite[Theorem~A.1]{brenner-hein} and in
Aprodu, Farkas, and Ortega~\cite[Proposition~1.3]{aprodu-farkas-ortega}.

The isogeny pushforward and splitting into translates are
classical constructions treated by Oda~\cite[\S1]{oda}.
Symmetric contraction, which we use to describe symmetric
powers of evaluation kernels, appears in Kaid and
Kasprowitz~\cite[Proposition~4.1, equation~(4.3)]{kaid-kasprowitz}.

Our contribution is the uniform deduction of natural cohomology
from these constructions. For $r>n$, symmetric contraction
identifies the duals of the graded kernels and cokernels with
$H^1$ and $H^0$ of $B\otimes\Sym^sK$. After isogeny pullback,
this bundle splits into line bundles of degree $nt-rs$.
Avoiding finitely many choices of $B$ handles degree zero,
giving maximal rank in every degree. The boundary $r=n$ uses
the classical rational Schwarzenberger construction
\cite[Example~1.7]{arrondo}. The passage from two critical
rank conditions to all degrees follows
\cite[Lemma~2.10]{chs}. We include proofs of these steps.

All curve constructions through Section~\ref{sec:rational} are
over an algebraically closed field of characteristic zero.
We descend the resulting open subset to $k$ in
Section~\ref{sec:generality}. We write $\PP(V)$ for the projective
space of lines in $V$, with homogeneous coordinate ring
$\Sym(V^*)$. A map of finite-dimensional vector spaces has
\emph{maximal rank} when it is injective or surjective.

\section{Multiplication of sections on a curve}\label{sec:sections}

Let $C$ be a smooth projective integral curve. Suppose that $L$
is a line bundle and that a base-point-free subspace
$V\subset H^0(C,L)$ of dimension $n+1$ gives an exact sequence
\begin{equation}\label{eq:evaluation}
 0\longrightarrow K\longrightarrow V\otimes\OO_C
 \xrightarrow{e}L\longrightarrow0.
\end{equation}
Let $B$ be another line bundle satisfying
\begin{equation}\label{eq:B}
 H^1(C,B)=0,\qquad h^0(C,B)=t,\qquad
 h^0(C,B\otimes L)=t+r.
\end{equation}
Multiplication of sections gives
\[
 m:H^0(C,B)\otimes V\longrightarrow H^0(C,B\otimes L).
\]
Its dual determines a matrix of linear forms over $S=\Sym(V^*)$:
\begin{equation}\label{eq:matrix}
 M:H^0(C,B\otimes L)^*\otimes S(-1)
 \longrightarrow H^0(C,B)^*\otimes S.
\end{equation}
After choosing bases, its degree-$s$ component is the
map $\mu_s$ in~\eqref{eq:mu}.

\begin{lemma}[The cohomology of the graded maps]\label{lem:sections}
For every $s\geq0$, the matrix~\eqref{eq:matrix} satisfies
\begin{equation}\label{eq:dual-cohomology}
 (\coker\mu_s)^*\simeq H^0(C,B\otimes\Sym^s K),\qquad
 (\ker\mu_s)^*\simeq H^1(C,B\otimes\Sym^s K).
\end{equation}
Moreover, its transpose has constant rank $t$ on $\PP(V)$,
and hence defines a Steiner bundle as in~\eqref{eq:steiner}.
\end{lemma}

\begin{proof}
For $s\geq1$, contraction with the quotient map $e$ gives
\begin{equation}\label{eq:contraction}
 0\longrightarrow\Sym^s K
 \longrightarrow\Sym^s V\otimes\OO_C
 \xrightarrow{\delta_s}\Sym^{s-1}V\otimes L
 \longrightarrow0,
\end{equation}
where
\[
 \delta_s(v_1\cdots v_s)=
 \sum_{j=1}^s v_1\cdots\widehat{v_j}\cdots v_s\otimes e(v_j).
\]
To verify exactness, split~\eqref{eq:evaluation} locally.
The summand $\Sym^{s-j}K\otimes L^j$ maps to the corresponding
summand of the target by multiplication by $j$. These scalars
are invertible for $1\leq j\leq s$ in characteristic zero.
The summand with $j=0$ is exactly the kernel.

Tensor~\eqref{eq:contraction} with $B$ and take cohomology.
Since $H^1(C,B)=0$ and $C$ is a curve, the result is
\begin{equation}\label{eq:cohomology-sequence}
 \begin{aligned}
 0\longrightarrow H^0(C,B\otimes\Sym^sK)
 &\longrightarrow H^0(C,B)\otimes\Sym^sV\\
 &\xrightarrow{H^0(\delta_s)}
 H^0(C,B\otimes L)\otimes\Sym^{s-1}V\\
 &\longrightarrow H^1(C,B\otimes\Sym^sK)
 \longrightarrow0.
 \end{aligned}
\end{equation}
Here $H^0(\delta_s)$ denotes the map after tensoring with $B$.

Choose dual bases $x_0,\ldots,x_n$ and $v_0,\ldots,v_n$.
The differential pairing
\[
 \langle x^\alpha,v^\beta\rangle=
 \begin{cases}
 \alpha!,&\alpha=\beta,\\
 0,&\alpha\ne\beta
 \end{cases}
\]
identifies $S_s^*$ with $\Sym^sV$.
Under this pairing, multiplication by $x_i$ is adjoint to
differentiation with respect to $v_i$. Consequently
$H^0(\delta_s)$ is precisely $\mu_s^*$, and
\eqref{eq:cohomology-sequence} gives~\eqref{eq:dual-cohomology}.
For $s=0$, the source of $\mu_0$ is zero; the same identities
follow directly from~\eqref{eq:B}.

At a point $[v]\in\PP(V)$, with $v\ne0$, the transpose of the
twisted sheaf map associated with $M$ is
\[
 H^0(C,B)\longrightarrow H^0(C,B\otimes L),
 \qquad b\longmapsto b\,e(v).
\]
The section $e(v)$ is nonzero because $V\subset H^0(C,L)$.
Multiplication by a nonzero section of a line bundle on an
integral curve is injective. The fiber map therefore has rank
$t$ at every point, proving the final assertion.
\end{proof}

Thus it suffices to choose $(C,L,V,B)$ for which the two groups
in~\eqref{eq:dual-cohomology} never occur simultaneously.
The elliptic construction below achieves this by splitting
the relevant bundles after a finite cover.

\section{The elliptic construction}\label{sec:elliptic}

We first record the cohomological facts used in the construction.

\begin{lemma}\label{lem:elliptic-cohomology}
Let $D$ be an elliptic curve and let $T$ be a line bundle on $D$.
If $\deg T>0$, then $H^1(D,T)=0$ and $h^0(D,T)=\deg T$.
If $\deg T<0$, then $H^0(D,T)=0$.
If $\deg T=0$ and $T\not\simeq\OO_D$, both cohomology groups vanish.

If $q:D\to C$ is a finite \'etale cover of degree $n$ in
characteristic zero and $W$ is a vector bundle on $C$, then
$H^i(C,W)$ is a direct summand of $H^i(D,q^*W)$ for every $i$.
\end{lemma}

\begin{proof}
The canonical bundle of an elliptic curve is trivial.
A line bundle of negative degree has no nonzero section,
and a degree-zero line bundle with a nonzero section is trivial.
The first assertions follow from these facts, Serre duality,
and Riemann--Roch.

For the last assertion, the unit and trace satisfy
\[
 \OO_C\longrightarrow q_*\OO_D\longrightarrow\OO_C,
 \qquad 1\longmapsto n.
\]
Dividing the trace by $n$ splits the unit. Tensoring with $W$,
applying the projection formula, and taking cohomology gives
the claimed direct summand. The trace construction is recalled
in~\cite[Tag~0BVH]{stacks}.
\end{proof}

\begin{proposition}[A matrix for $r>n$]\label{prop:elliptic}
Suppose $n\geq1$, $t\geq1$, and $r>n$.
There are curve data satisfying~\eqref{eq:evaluation}
and~\eqref{eq:B} for which the matrix~\eqref{eq:matrix}
has maximal rank in every degree $s\geq0$. More precisely,
\begin{equation}\label{eq:rank-directions}
 \begin{aligned}
 nt-rs>0&\ \Longrightarrow\ \ker\mu_s=0,\\
 nt-rs<0&\ \Longrightarrow\ \coker\mu_s=0,\\
 nt-rs=0&\ \Longrightarrow\ \mu_s\text{ is an isomorphism}.
 \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Choose an elliptic curve $D$ and a cyclic subgroup of order $n$.
The quotient is a cyclic \'etale isogeny
\[
 q:D\longrightarrow C,\qquad \deg q=n.
\]
For $n=1$, take the identity. Write $G$ for the group of deck
translations, and choose a line bundle $A$ of degree $r$ on $D$.
Set $Q=q_*A$. It is a vector bundle of rank $n$, and finite
pushforward and Riemann--Roch give
\[
 \deg Q=\chi(C,Q)=\chi(D,A)=r,\qquad h^0(C,Q)=r.
\]
Base change gives
\begin{equation}\label{eq:split}
 q^*Q\simeq\bigoplus_{g\in G}g^*A.
\end{equation}
Indeed, $D\times_C D$ is the disjoint union of the graphs of
the translations in $G$, so each component contributes one
of these line bundles.

The bundle $Q$ is globally generated. For any $p\in C$, finite
pushforward and the projection formula give
\[
 H^1(C,Q(-p))\simeq
 H^1\bigl(D,A\otimes q^*\OO_C(-p)\bigr)=0,
\]
because the line bundle on the right has degree $r-n>0$.
The evaluation map $H^0(C,Q)\to Q|_p$ is therefore surjective.

We next choose $n+1$ sections generating $Q$ at every point.
Let $\mathcal T=H^0(C,Q)^{\oplus(n+1)}$.
For a fixed $p$, evaluation maps $\mathcal T$ onto the space
of $n\times(n+1)$ scalar matrices. The matrices of rank at most
$n-1$ have codimension two. The closed incidence of pairs
$(p,\mathbf u)$ for which the sections $\mathbf u$ do not
span $Q|_p$ thus has dimension at most $\dim\mathcal T-1$.
Its image in $\mathcal T$ is closed, since $C$ is projective.
A tuple outside that image generates $Q$ everywhere.

For the resulting map from $U\otimes\OO_C$, with $\dim U=n+1$,
let $L^{-1}$ denote its kernel. We obtain
\begin{equation}\label{eq:Q-evaluation}
 0\longrightarrow L^{-1}\longrightarrow U\otimes\OO_C
 \longrightarrow Q\longrightarrow0,\qquad \deg L=r.
\end{equation}
Dualizing gives~\eqref{eq:evaluation} with $K=Q^*$ and $V=U^*$.
By~\eqref{eq:split}, $q^*K$ is a direct sum of line bundles
of degree $-r$, so $H^0(C,K)=0$ by
Lemma~\ref{lem:elliptic-cohomology}. The map
$V\to H^0(C,L)$ is consequently injective.
Thus $V$ is the required base-point-free subspace.

Choose $B\in\Pic^t(C)$, with a restriction to be imposed below.
Both $B$ and $B\otimes L$ have positive degree, so
Lemma~\ref{lem:elliptic-cohomology} gives~\eqref{eq:B}.
For
\[
 T_s=B\otimes\Sym^sK
\]
the splitting~\eqref{eq:split} yields
\begin{equation}\label{eq:symmetric-split}
 q^*T_s\simeq
 \bigoplus_{\substack{\alpha_g\geq0\\\sum_{g\in G}\alpha_g=s}}
 q^*B\otimes\bigotimes_{g\in G}(g^*A)^{-\alpha_g}.
\end{equation}
Every line bundle in this sum has degree
\begin{equation}\label{eq:common-degree}
 nt-rs.
\end{equation}
If this number is positive, Lemma~\ref{lem:elliptic-cohomology}
gives $H^1(C,T_s)=0$; if it is negative, it gives $H^0(C,T_s)=0$.

There is at most one integer $s$ for which $nt-rs=0$.
At that degree, choose $B$ so that none of the finitely many
summands in~\eqref{eq:symmetric-split} is trivial.
For each multi-index $\alpha$, the forbidden condition is
\begin{equation}\label{eq:forbidden}
 q^*B\simeq\bigotimes_{g\in G}(g^*A)^{\alpha_g}.
\end{equation}
It excludes only finitely many points of $\Pic^t(C)$.
In fact, two solutions differ by an element of the kernel of
$q^*:\Pic^0(C)\to\Pic^0(D)$. The norm identity
$\Nm_q(q^*P)\simeq P^{\otimes n}$ puts this kernel in the finite
$n$-torsion subgroup of $\Pic^0(C)$.
Since $\Pic^t(C)$ is an elliptic curve over an infinite
algebraically closed field, it has points outside the finite
union of forbidden sets.

For this choice of $B$, every degree-zero summand is nontrivial.
Both cohomology groups of $T_s$ then vanish, again by
Lemma~\ref{lem:elliptic-cohomology}.
The one chosen line bundle $B$ therefore provides the required
vanishings for all $s\geq0$.
Lemma~\ref{lem:sections} now proves~\eqref{eq:rank-directions}.

Finally, the difference between the target and source dimensions
of $\mu_s$ is
\begin{equation}\label{eq:dimension-difference}
 t\binom{n+s}{n}-(t+r)\binom{n+s-1}{n}
 =\binom{n+s-1}{n-1}\left(t-\frac{rs}{n}\right),
\end{equation}
where the second term on the left is zero at $s=0$.
Its sign is the sign of~\eqref{eq:common-degree}, so these
vanishings give maximal rank in the required direction.
\end{proof}

\section{The rational boundary case}\label{sec:rational}

\begin{proposition}[A matrix for $r=n$]\label{prop:rational}
For $n,t\geq1$ and $r=n$, there are curve data
satisfying~\eqref{eq:evaluation} and~\eqref{eq:B}
whose matrix has maximal rank in every degree.
It is injective for $s<t$, an isomorphism for $s=t$,
and surjective for $s>t$.
\end{proposition}

\begin{proof}
Take
\[
 C=\PP^1,\qquad L=\OO_{\PP^1}(n),\qquad
 V=H^0(\PP^1,L),\qquad B=\OO_{\PP^1}(t-1).
\]
For the degree-$n$ monomial basis $x^{n-j}y^j$, $0\leq j\leq n$,
the adjacent relations give a map
\[
 \OO_{\PP^1}(-1)^{\oplus n}\longrightarrow
 \OO_{\PP^1}^{\oplus(n+1)}
\]
whose column indexed by $0\leq j<n$ has $-y$ in row $j$, $x$ in row $j+1$,
and zero elsewhere. These columns lie in the evaluation kernel.
They are independent wherever $x\ne0$ or $y\ne0$, and hence at
every point of $\PP^1$. Comparing ranks in the evaluation
sequence proves
\[
 K\simeq\OO_{\PP^1}(-1)^{\oplus n}.
\]
Also $h^0(B)=t$, $h^0(B\otimes L)=t+n$, and $H^1(B)=0$.

It follows that
\[
 B\otimes\Sym^sK
 \simeq\OO_{\PP^1}(t-s-1)^{
 \oplus\binom{n+s-1}{n-1}}.
\]
The line bundle on the right has only $H^0$ when $s<t$,
no cohomology when $s=t$, and only $H^1$ when $s>t$.
The assertions follow from Lemma~\ref{lem:sections}.
\end{proof}

\section{Generality and cohomology in every twist}\label{sec:generality}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $\mathcal M$ be the affine space of $t\times(t+r)$
matrices with entries in $S_1$, and put
\[
 \beta=\left\lfloor\frac{nt}{r}\right\rfloor,\qquad
 \alpha=\left\lceil\frac{nt}{r}\right\rceil.
\]
Impose on a matrix $M\in\mathcal M$ the conditions that
$\mu_\beta$ be injective and $\mu_\alpha$ be surjective.
They are open rank conditions. If $\beta=0$, the first
condition is vacuous. If $\alpha=\beta$, they say that
one square map is invertible.
Propositions~\ref{prop:elliptic} and~\ref{prop:rational}
give a matrix satisfying both, so their intersection is nonempty.

These two conditions imply maximal rank in every degree.
Injectivity propagates downward: a nonzero homogeneous vector
in $\ker\mu_s$ for $s<\beta$ could be multiplied by a nonzero
monomial to give a nonzero vector in $\ker\mu_\beta$.
Surjectivity propagates upward: the graded module
\[
 N=\coker\bigl(M:S(-1)^{\oplus(t+r)}\to S^{\oplus t}\bigr)
\]
is generated in degree zero. Hence $N_\alpha=0$ implies
$N_s=0$ for all $s\geq\alpha$.
Since $\alpha$ and $\beta$ are equal or consecutive,
every nonnegative degree is covered.
The dimension comparison~\eqref{eq:dimension-difference}
shows that the injective and surjective ranges are the ones
required for maximal rank.

In particular, $N$ has finite length.
Sheafifying $M$ and twisting by $\OO_{\PP^n}(1)$ gives
a surjection
\[
 \OO_{\PP^n}^{\oplus(t+r)}
 \longrightarrow\OO_{\PP^n}(1)^{\oplus t}.
\]
Its kernel $E$ is locally free. Dualizing gives
\eqref{eq:steiner} with $F=E^*$.

For a twist $a=s-1\geq-1$, the exact sequence
\begin{equation}\label{eq:kernel-twist}
 0\longrightarrow E(a)\longrightarrow
 \OO_{\PP^n}(a)^{\oplus(t+r)}
 \longrightarrow\OO_{\PP^n}(a+1)^{\oplus t}
 \longrightarrow0
\end{equation}
and the cohomology of line bundles on projective space yield
\begin{equation}\label{eq:E-cohomology}
 H^0(\PP^n,E(s-1))=\ker\mu_s,\qquad
 H^1(\PP^n,E(s-1))=\coker\mu_s.
\end{equation}
All higher groups vanish, and maximal rank ensures that
these two groups are not simultaneously nonzero.

For $a\leq-2$, both line bundles in~\eqref{eq:kernel-twist}
have no global sections and no intermediate cohomology.
The long exact sequence therefore leaves only
$H^n(\PP^n,E(a))$ as a possible nonzero group.
When $n=1$, the same conclusion follows directly from
the vanishing of $H^0$ of the two line bundles.
These line-bundle cohomology statements are recorded
in~\cite[Tag~01XT]{stacks}.
Thus $E$ has natural cohomology in every twist.
Serre duality gives
\[
 H^i(\PP^n,F(a))\simeq
 H^{n-i}(\PP^n,E(-a-n-1))^*,
\]
so $F$ has natural cohomology as well.

It remains to justify the assertion over the original field $k$.
The two critical maps are universal matrices whose entries
are integer polynomials in the coefficients of $M$.
The construction over an algebraic closure gives maximal minors
of the two maps with nonzero product. This product is a nonzero
polynomial over $\mathbb Q$, hence also over $k$.
Its nonvanishing defines a nonempty open subset of $\mathcal M_k$.
An infinite field has rational points in any such open subset
of affine space. The same rank and cohomology arguments apply
to these matrices over $k$, completing the proof.
\end{proof}

We record the resulting dimensions explicitly.

\begin{corollary}\label{cor:dimensions}
For a matrix in the open subset of Theorem~\ref{thm:main}, let
$E=F^*$ and set, for $s\geq0$,
\[
 D_s=t\binom{n+s}{n}-(t+r)\binom{n+s-1}{n},
\]
with the second binomial interpreted as zero at $s=0$. Then
\[
 h^0(\PP^n,E(s-1))=\max\{-D_s,0\},\qquad
 h^1(\PP^n,E(s-1))=\max\{D_s,0\}.
\]
All higher cohomology groups in these twists vanish.
The graded module $N=\coker M$ has Hilbert series
\[
 \Hilb_N(z)=
 \left[\frac{t-(t+r)z}{(1-z)^{n+1}}\right]_+,
\]
where positive truncation keeps the coefficients preceding the
first nonpositive coefficient and sets that coefficient and
all later coefficients to zero.
\end{corollary}

\begin{proof}
The formulas for $E$ follow from~\eqref{eq:E-cohomology},
maximal rank, and the difference between the two vector-space
dimensions. The coefficient of degree $s$ in the displayed
rational expression is $D_s$. Formula~\eqref{eq:dimension-difference}
shows that its sign changes at $s=nt/r$ and cannot become
positive again. Since $\dim_kN_s=\max\{D_s,0\}$,
the Hilbert-series formula follows.
\end{proof}

\end{document}